\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\intt}{\operatorname{int}}
\newcommand{\relint}{\operatorname{relint}}
\newcommand{\ext}{\operatorname{ext}}

\newcommand{\R}{\mathbb{R}}

\newcommand{\LT}{\mathsf{L}}
\usepackage{tikz}

\newcommand{\face}{\operatorname{face}}

\newcommand{\Pos}{\mathcal{P}}

\newcommand{\DD}{\mathsf D}
\newcommand{\Q}{\mathcal Q}
\newcommand{\K}{\mathcal K}
\newcommand{\EE}{\widehat E}
\newcommand{\CP}{\mathrm{CP}}
\newcommand{\1}{\mathbf 1}
\newcommand{\eeq}{e_{\mathrm{eq}}}
\newcommand{\est}{e_{\mathrm{st}}}
\newcommand{\eext}{e_{\mathrm{ext}}}
\newcommand{\eout}{e_{\mathrm{out}}}
\newcommand{\enear}{e_{\mathrm{near}}}
\newcommand{\ecmp}{e_{\mathrm{cmp}}}
\newcommand{\eref}{e_{\mathrm{ref}}}
\newcommand{\eav}{e_{\mathrm{av}}}
\newcommand{\Dlab}{D_{\mathrm{lab}}}
\newcommand{\dref}{\delta_{\mathrm{ref}}}
\newcommand{\Favg}{F_{\mathrm{av}}}
\newcommand{\hs}{h_*}
\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Steering Errors and Heralded Simulation in Quantum Reconstruction},pdfsubject={Quantum reconstruction from dense purification and uniform steering errors},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries Steering Errors and Heralded Simulation\\[.15em] in Quantum Reconstruction}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
Can the error in steering a labelled ensemble determine the ability to simulate an arbitrary quantum instrument? We work in a finite-dimensional causal operational theory with locally identifiable channels and a dense set of purifiable states on each system. The purifying system may vary with the state and precision. We prove that the limiting worst error for steering equiprobable ensembles equals the worst error for producing arbitrary extensions of the same marginal. It also equals the limiting error for converting pure states with nearby marginals, even with the source fixed before taking the limit and the supremum over sources taken afterwards. If the common error is below one, the state spaces and tensor products are complex quantum, and every state has a purification on a copy. The error then equals one minus the optimal uniform heralded success probability for finite instruments in operational closure. The same number governs worst-case average gate infidelity and simulation with a reference. We give examples attaining every intermediate value and separate exact heralding in closure from heralding by a finite circuit.
\end{abstract}

\section{Introduction}

A laboratory holds one part of a pure preparation. A second laboratory can either measure its share and announce a label, or return a physical system. In the first task it is asked to produce a prescribed ensemble in the first laboratory. In the second it is asked to produce prescribed correlations with the returned system. Every solution of the second task can transmit a label. The converse is less clear, since a measurement that answers a particular question about correlations may destroy the information needed to answer another one.

We compare the two tasks in a theory whose state spaces, composites and permitted measurements are initially unknown. The comparison is quantitative. A third task asks for conversion between purifications whose first marginals are slightly different. The auxiliary systems can grow while the mismatch decreases. We show that all three tasks give the same worst error. A strict uniform bound below the maximal error already determines the state spaces. Its value gives the optimal uniform success probability for exact simulation of finite instruments in operational closure.

\paragraph{Steering and purification.}
In quantum theory the ensemble classification of Hughston, Jozsa and Wootters \cite{hjw14} explains how measurements on a purification realize decompositions of its marginal. Chiribella, D'Ariano and Perinotti \cite{cdp,cdp2} developed the operational consequences of purification with reversible uniqueness. Nakahira \cite{nakahira} reconstructs quantum theory from local equivalence and either of two purification principles. Barnum, Gaebler and Wilce \cite[Propositions~5.7--5.8]{bgw} relate universal steering to homogeneity under restrictions on the steering system. Here every existing pure source is tested, but there need initially be no pure source for a particular boundary marginal. Even when a pure source exists, the prescribed steering experiment may have a positive error.

\paragraph{Access and generation.}
Winczewski et al.\ \cite[Propositions~10--11 and Theorem~23]{complete} distinguish these two properties of a given extension. Generation implies access. They discuss why the converse can fail in general and prove an equivalence in the theory of non-signalling behaviours. Chiribella \cite[Principle~3 and Proposition~4]{universal} studies universal extensions with a nonzero weight and obtains deterministic generation under a purification postulate. Our comparison uses ordinary channels, infimal errors and a supremum over all available pure sources, including products with independent resources. A single source can have zero steering error and strictly positive extension error even after taking closures, as shown in Section~\ref{sec:select}.

\paragraph{Relation to the exact problem.}
Ordinary conversion by a channel suffices for reconstruction when every state has a purification \cite{qr1}. Dense purifiability with pure-state transitivity yields a different route to the state spaces \cite{qr3}. Density and even perfect conversion at coincident marginals can also coexist with a nonquantum disk \cite{qr4}. The distinction between a limit of nearby comparisons and comparison at equality is therefore essential. The optimization in \cite{qr2} concerns unequal marginals when all quantum channels are available. Our error takes an infimum over the channels of the theory under study, including theories in which their closure is a proper subset of the quantum channels.

Under stronger reversible control hypotheses, \cite[Proposition~A.1 and Corollary~A.2]{qr9} and \cite[Corollary~3]{qr15} obtain a physical instrument with any prescribed success probability below one. Here the common success probability can lie strictly between zero and one. We determine its optimal value in the closure of entire tests and exhibit a gate for which no positive exact success probability is attainable by a finite circuit.

\paragraph{Method.}
We first insert one prescribed extension at a uniformly chosen position among many candidate outputs. Counting the occupations of a basis of states gives an order inequality in a general state cone. It lets a selector use classical steering to return a physical system. A separate repetition argument turns any obstruction to exact conversion by a normalization-nonincreasing rescaled map into an error tending to one. The resulting maps allow a conditional extension to be lifted through an extreme effect. Varying this effect produces the infinitesimal filters needed for homogeneity.

We use the homogeneous-square classification and the product-coordinate lemma of \cite{qr1}, restated with their hypotheses in Section~\ref{sec:geometry}. The operational argument leading to these hypotheses uses neither pure-state transitivity nor exact purifiability. Finally, a test on all but one randomly chosen output of a joint simulation recovers a heralded gate on the remaining input. This last argument keeps the failure outcome, which is essential for a statement about probabilities.

\section{Operational setting and main result}\label{sec:setting}

\subsection{States, tests and closure}

We use the finite-dimensional causal operational framework of \cite{nakahira,qr1}. The given system types include a trivial system and are closed under finite composition. Reassociation and exchange are reversible identifications of the whole composite. Circuits allow sequential and parallel composition, arbitrary finite classical randomization, conditioning, coarse-graining and discarding. States and effects separate one another. A physical test is a jointly realizable finite family of events whose sum is a deterministic transformation, or channel. Summing to a channel alone is not assumed to imply joint realizability. A measurement is a test with trivial output. Any one of its outcomes can be treated as a binary effect by merging the others. Equality of transformations means equality in all circuits, including those with a spectator system.

For a system $A$ write $V_A$ for its real state space, $C_A$ for its closed pointed generating cone, $u_A$ for its unique deterministic effect and
\[
 \Omega_A=\{x\in C_A:u_A(x)=1\},\qquad P_A=\ext\Omega_A .
\]
The compact base $\Omega_A$ consists exactly of the physically preparable normalized states, also on composites. We take $u_A$ strictly positive on nonzero positive vectors. Internal states are in $\relint\Omega_A$. We use $x\le y$ for $y-x\in C_A$, and $u_{AB}=u_A\otimes u_B$. Subscripts on states also denote marginals. A purification of $\rho$ is a normalized pure joint state with marginal $\rho$. At least one system admits two perfectly distinguishable states. By taking tensor powers we may thus encode any finite list of classical flags.

The following assumptions apply also to composites.
\begin{description}
\item[$\LT$.] If two channels agree on all isolated inputs and readouts, they agree in every circuit.
\item[$\DD$.] For each $A$ the set
$\{\psi_A:\psi\in P_{AB}\ \text{for some }B\}$ is dense in $\Omega_A$.
\end{description}
There is no bound on the dimension of $B$ in $\DD$, and no closedness assumption on $P_A$.

\paragraph{Consequences of local equivalence.}
We recall the argument of \cite[Lemmas~2 and~3]{qr1}. Choose a normalized basis $\rho_0,\ldots,\rho_{m-1}$ and its dual rows $a_i$. On isolated states the identity equals
\[
 \rho_0 u_A+\sum_{i=1}^{m-1}(\rho_i-\rho_0)a_i .
\]
Every $a_i$ is a real linear combination of physical binary effects. For such an effect $b$, $(\rho_i-\rho_0)b$ is the difference of two channels obtained by measuring and preparing. Moving negative coefficients across the equality and normalizing gives equal mixtures of channels. By $\LT$ the equality survives any extension. Applying it on one arm expresses every joint state in the span of products. Product effects distinguish the coefficients, so $V_{AB}=V_A\otimes V_B$. In particular the action of an event on isolated inputs determines its action with every spectator.

If one marginal is pure, each conditional substate obtained by measuring the opposite arm is proportional to that marginal. Product effects then identify the joint state as a product. Decomposing a product of pure states proves its purity. These facts apply to all regroupings of the wires.

\paragraph{Two kinds of closure.}
Let $\mathcal B_A$ be the set of physical binary effects and $\Pos(A,B)$ the cone generated by physical events. Put
\begin{equation}\label{eq:cones}
 \EE_A=\overline{\operatorname{cone}(\mathcal B_A)},\qquad
 \Q(A,B)=\overline{\Pos(A,B)},\qquad
 \K(A,B)=\{T\in\Q(A,B):u_BT\le u_A\}.
\end{equation}
The last inequality holds on $C_A$. Each cone is taken in a fixed finite-dimensional space. Elements of $\Q$ preserve positivity on every extension, by continuity of composition. The set $\K$ is compact because the images of a normalized basis lie in a compact set of substates. Its maps can be composed in parallel by applying one at a time and using the marginal to bound the total mass. The definition does not require the missing effect $u_A-u_BT$ to be physical.

By contrast, the \emph{operational closure} of a set of instruments is taken at fixed input, output and ordered outcome list, with no rescaling. The whole family, including any failure branch, must be a limit of physical tests. We use this closure only for finite lists. All norms give the same topology on the relevant fixed spaces.

\subsection{Errors seen by physical tests}

Following \cite[Section~2]{qr4}, for normalized states put
\[
 D_A(x,y)=\sup_{b\in\mathcal B_A}|b(x-y)|.
\]
This distance lies in $[0,1]$, induces the ordinary topology and contracts under channels. For a pure source $\psi_{XB}$ and a normalized target $\xi_{XC}$, write
\begin{equation}\label{eq:c}
 c(\psi,\xi)=\inf_{T:B\to C\ \mathrm{channel}}
 D_{XC}\big((\id_X\otimes T)\psi,\xi\big).
\end{equation}
All infima over devices are over physical devices unless explicitly stated otherwise. Define
\begin{align}
 \ecmp&=\sup_{\psi,\phi\in P_{XX}:\,\psi_X=\phi_X} c(\psi,\phi),&
 \eext&=\sup_{\psi\in P_{XB},\,\xi\in\Omega_{XC}:\,\psi_X=\xi_X} c(\psi,\xi).
 \label{eq:matched}
\end{align}
Here and below unspecified types in a supremum range over the given systems. Allowing different auxiliaries in $\ecmp$ gives the same value. Indeed, pad the retained system to $XBC$ with pure blanks and pad both auxiliaries to copies of $XBC$. Prepare the input blanks and discard the output blanks of a comparison on this doubled system. Discarding the extra retained blanks can only reduce the error.

\paragraph{Steering.}
For $\rho=\psi_X$, an ensemble is a finite list $x_i\in C_X$ summing to $\rho$. Its probabilities are $u_X(x_i)$. A measurement $(b_i)$ on $B$ produces $y_i=(\id_X\otimes b_i)\psi$. Put
\begin{equation}\label{eq:lab}
 \Dlab(x,y)=\sup_{f_i\in\mathcal B_X}\left|\sum_i f_i(x_i-y_i)\right|,
 \qquad
 \est=\sup_{\psi,(x_i)}\inf_{(b_i)}\Dlab(x,y).
\end{equation}
The final binary test may depend on the announced label. Let $\eeq(n)$ be the same error for exactly $n$ labels of equal target probability $1/n$. The produced probabilities need not be uniform.

\paragraph{Two limits for pure targets.}
We use the comparison errors of \cite[Sections~2 and~6]{qr4}. At fixed $X$, vary both pure states and both auxiliaries. Put
\begin{align}
 m_X(t)&=\sup\{c(\psi,\phi):\psi\in P_{XB},\ \phi\in P_{XC},\
                 D_X(\psi_X,\phi_X)\le t\},\notag\\
 \enear&=\sup_X\lim_{t\downarrow0}m_X(t).
 \label{eq:near}
\end{align}
Alternatively, fix the entire pure source $\psi_{XB}$, put $\rho=\psi_X$ and consider unequal target marginals along inward directions. For $0<\delta<1$ put
\begin{align}
 A_\psi(\delta)&=\sup\{c(\psi,\phi):\phi\in P_{XC},\
 \phi_X=(1-\delta)\rho+\delta\tau,\ 
 \tau\in\relint\Omega_X,\ \tau\ne\rho\},\notag\\
 \eout&=\sup_{X,B,\psi}\lim_{\delta\downarrow0}A_\psi(\delta).
 \label{eq:out}
\end{align}
The suprema include all indicated auxiliary types. An empty supremum of errors is zero. Both limits exist by nesting. In \eqref{eq:out} the size of a usable neighborhood can depend on the source itself.

\subsection{The common error}

By \emph{quantum geometry} we mean order isomorphisms onto full complex Hermitian matrix spaces with positive semidefinite cones and trace as unit, simultaneously compatible with the complex tensor product up to a unitary change of basis on each composite. The given types need not exhaust all matrix sizes. In such coordinates, $\CP(A,B)$ denotes the cone of completely positive maps. An ideal finite quantum instrument $\mathcal M=(M_i):A\to B$ has completely positive branches summing to a trace-preserving map. Define
\begin{equation}\label{eq:h}
 \begin{split}
 h(\mathcal M)&=\max\{p\in[0,1]:((pM_i)_i,F)\in
       \overline{\mathsf{Instr}_{\rm phys}}\ \text{for some }F\},\\
 \hs&=\inf_{\mathcal M}h(\mathcal M).
 \end{split}
\end{equation}
The event $F$ has a separate observable label. The maximum exists by compactness in Choi coordinates and feasibility of $p=0$. The input-independent success probability is $p$. A larger probability can be reduced to any smaller one by randomly reassigning successes to failure. Thus $\hs$ itself works for each target, even when no target minimizes $h$. We only use \eqref{eq:h} once the quantum geometry is given or proved.

\begin{theorem}[Uniform error and reconstruction]\label{thm:main}
Assume $\LT$ and $\DD$. Then
\begin{equation}\label{eq:main}
 \boxed{\displaystyle
 \lim_{n\to\infty}\eeq(n)=\est=\eext=\eout=\enear=:E .}
\end{equation}
The following conditions are equivalent.
\begin{enumerate}
 \item $E<1$.
 \item Every state has a purification on some system and $\ecmp<1$.
 \item The theory has quantum geometry and $\hs>0$.
\end{enumerate}
Under these conditions every state has a pure extension on a copy of its own type, $\Q(A,B)=\CP(A,B)$ for every pair, and
\begin{equation}\label{eq:success}
 \boxed{\displaystyle E=\ecmp=1-\hs .}
\end{equation}
In general $\ecmp\le E$, and the gap can be one.
\end{theorem}

\begin{corollary}[Two endpoints]\label{cor:ends}
Under the same assumptions, $E=0$ is equivalent to quantum geometry with every finite quantum instrument in operational closure. For this conclusion it suffices that each pure source can steer every equiprobable ensemble of its marginal to arbitrary accuracy for label counts in an unbounded set that may depend on the source.

Assume further that every ordered pair in \eqref{eq:matched} defining $\ecmp$ admits exact conversion by a physical channel on the second copy. Either $E=0$ and all finite quantum instruments are actual, or $E=1$ and some state has no purification on any auxiliary.
\end{corollary}

The proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:ends} is completed in Section~\ref{sec:end}. The quantitative statement for simulation with a reference and average gate infidelity is Theorem~\ref{thm:metric}. The uniform bound in condition~1 cannot be replaced by one strict bound for each $X$ separately (Proposition~\ref{prop:fixed}).

\section{Returning a system by choosing a label}\label{sec:select}

Fix a pure $\psi_{XB}$ of marginal $\rho$. Independently prepare a pure $\Gamma_{C^nF}$ of marginal $\sigma$ on $C^n$. A measurement on $BF$ selects one of $n$ registers. Test $X$ and the selected register by the same binary effect $f$ on $XC$ for every label. Denote this effect on $XC^n$ by $f_i$ when register $i$ is retained. For an equiprobable decomposition $(v_i)$ of $\rho\otimes\sigma$, compare
\begin{equation}\label{eq:score}
 P=\sum_i f_i(v_i),\qquad
 Q=\sup_{(b_i)\ \mathrm{on}\ BF}\sum_i f_i\big((\id_{XC^n}\otimes b_i)(\psi\otimes\Gamma)\big).
\end{equation}
Let $g_n$ be the supremum of $P-Q$ over the stated choices. The selector may depend on $f$. The ideal benchmark $P$ can be sampled by drawing a label and preparing the corresponding normalized state directly. In the selection task the only choice is a physical measurement on $BF$ with the stated routing rule.

\begin{theorem}[Selection and extension]\label{thm:selection}
Under $\LT$ and $\DD$,
\[
 0\le g_n\le\eeq(n)\le\est\le\eext .
\]
For each output type $C$ there is a finite $K_C$ such that every matched pair $\psi_{XB},\xi_{XC}$ with pure source satisfies
\begin{equation}\label{eq:fixedloss}
 c(\psi,\xi)\le g_n+\frac{K_C}{n+K_C}.
\end{equation}
Consequently $\lim_n g_n=\lim_n\eeq(n)=\est=\eext$.
\end{theorem}

We need a way to distribute a signal over candidate registers. Port-based teleportation \cite{ih9,pbt} uses a label to route a subsystem. In matrix dimension $d$, the Bell-state insertion inequality of \cite[Lemma~3]{qr5} has weight $n/(n+d^2-1)$. Applying a completely positive map on the reference taking the normalized Bell projector to $\xi$ gives the same weight for any quantum signal. This map need not preserve trace. The convex split lemma \cite{adj9} studies a signal among independent quantum registers. Here we need an order inequality in the actual state cone before classification, with a common background that can be correlated.

\begin{lemma}[Insertion with a common background]\label{lem:count}
Assume $\LT$. For each $C,n$ there are a normalized state $B_{n-1}$ on $C^{n-1}$ and a positive $W_n$ on $C^n$, both mixtures of products up to normalization, such that for every $\xi_{XC}$ of marginal $\rho$,
\begin{equation}\label{eq:insert}
 \xi_i=\xi_{XC_i}\otimes(B_{n-1})_{C_{\ne i}},\qquad
 Y_n=\frac1n\sum_i\xi_i\le \rho\otimes W_n,\qquad
 u(W_n)=1+K_C/n .
\end{equation}
\end{lemma}
\begin{proof}
Choose a basis of normalized states $z_1,\ldots,z_l$ on $C$, with dual rows $a_j$. Expand $a_j$ in physical binary effects, and let $\kappa_j$ be the absolute sum of the negative coefficients in this fixed expansion. The conditional of any binary effect is between $0$ and $\rho$, so
\[
 x_j=(\id_X\otimes a_j)\xi,\quad
 \xi=\sum_j x_j\otimes z_j,\quad
 \sum_jx_j=\rho,\quad x_j\ge-\kappa_j\rho .
\]
For each nonnegative integer vector $h$ of total $r$ let $Z_h$ be the uniform mixture of strings containing $h_j$ copies of $z_j$. Put
\[
 M_r=\binom{r+l-1}{l-1},\qquad B_r=M_r^{-1}\sum_{|h|=r} Z_h .
\]
Thus the count vectors are uniform. For $r=0$ take the trivial state. Inserting $z_j$ at a uniform position in $Z_h$ gives $Z_{h+e_j}$ by permutation invariance. For a final count $h$ there is one preceding count for each $j$ with $h_j>0$. Hence
\begin{align*}
 Y_n&=\frac1{M_{n-1}}\sum_{|h|=n}\Big(\sum_{j:h_j>0}x_j\Big)\otimes Z_h,\\
 W_n&=\frac1{M_{n-1}}\sum_{|h|=n}\Big(1+\sum_{j:h_j=0}\kappa_j\Big) Z_h .
\end{align*}
The difference in \eqref{eq:insert} is a sum of positive products
$(x_j+\kappa_j\rho)\otimes Z_h/M_{n-1}$ over missing indices. For $l>1$ each index is missing in $\binom{n+l-2}{l-2}$ counts. Dividing by $M_{n-1}$ gives $(l-1)/n$, while $M_n/M_{n-1}=1+(l-1)/n$. Thus $K_C=(l-1)(1+\sum_j\kappa_j)$, also valid for $l=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:selection}]
The zero test gives $g_n\ge0$. The source $\psi\otimes\Gamma$ is pure. Its test family $(f_i)$ is one allowed in \eqref{eq:lab}, giving the first upper bound. The second follows by inclusion. For the last, encode an ensemble as $\sum_i x_i\otimes z'_i$ with distinguishable flags $z'_i$. Reading the flag after a channel from $B$ induces a physical measurement. Any final test conditional on that label is a binary test on the extension, giving $\est\le\eext$.

Fix a matched pair. With $w=u(W_n)$ and $0<\eta<1$, the states
$(1-\eta)W_n/w+\eta\chi$, for internal $\chi$, form a nonempty relatively open subset of $\Omega_{C^n}$. By $\DD$ choose a purifiable $\sigma$ in this subset and a pure extension $\Gamma$. This choice is independent of $X,\psi,\xi$. Taking $p=(1-\eta)/w$ gives
\[
 R=\rho\otimes\sigma-pY_n\ge0,\qquad
 v_i=\frac{p}{n}\xi_i+\frac1n R .
\]
The $v_i$ sum to $\rho\otimes\sigma$ and have mass $1/n$. In particular $P\ge p f(\xi)$. Every selector in $Q$ defines a channel $B\to C$ by preparing $\Gamma$ locally, measuring $BF$ and routing register $i$. Therefore, for every $f$,
\[
 f(\xi)-\sup_T f\big((\id_X\otimes T)\psi\big)\le g_n+1-p .
\]
The supremum of the left side over $f$ equals $c(\psi,\xi)$. Indeed both states have mass one, so complementation removes the absolute value. On the compact convex closures of the physical binary tests and the channel output set the payoff is affine in each variable. Minimax \cite{sion} interchanges the two optimizations. Taking $\eta\downarrow0$ proves \eqref{eq:fixedloss}. First take the lower limit in $n$ at the fixed pair and only then the supremum over pairs. This proves the assertion without a uniform bound on $K_C$.
\end{proof}

Thus $\eext=1$ precisely when there is a sequence of these experiments with $n\to\infty$, $P\to1$ and $Q\to0$. A single binary score still permits an increasing number of selector outcomes. Appendix~\ref{app:iid} shows that the resource can even be taken to be independent copies of a single pure state for each $C$.

\paragraph{Why the equality can fail at a fixed source.}
Consider three distinct qubit types $X,B,C$. Allow all quantum states on finite lists of these wires, type-preserving routing, destructive quantum measurements on single wires, discarding and classical control. Product measurements separate states, so $\LT$ holds, and all states have purifications. For the Bell source $\Phi_{XB}$ every ensemble of $I_X/2$ can be steered exactly, using the measurement with effects $2x_i^{\mathsf T}$ in the computational basis defining the Bell vector.

In contrast, every channel from $B$ to $C$ measures and prepares. Before the input is read or discarded, all resources are independent of it. No joint measurement is available and the input cannot itself reach the output. Conditional on the record, the output is prepared independently of the input. Thus the state on $XC$ is separable, also in the limit. Choose one of the three Pauli bases uniformly, measure it on $X$ and its complex conjugate on $C$, and accept equal labels. With $\Phi$ the projector onto $(|00\rangle+|11\rangle)/\sqrt2$, the acceptance effect is
\[
 \frac{1}{3}\sum_{j=1}^3\frac{I+\sigma_j\otimes\sigma_j^{\mathsf T}}2
 =\frac{I+2\Phi}{3}.
\]
It accepts $\Phi_{XC}$ with certainty and any separable state with probability at most $2/3$, since a product vector has squared overlap at most $1/2$ with the Bell vector. Hence $c(\Phi_{XB},\Phi_{XC})\ge1/3$. The proof of Theorem~\ref{thm:selection} uses steering on $\psi\otimes\Gamma$, which need not have the steering ability of $\psi$ alone.

\paragraph{Size of the insertion loss.}
For a perfectly correlated uniform pair of $d$ distinguishable letters, the mass in \eqref{eq:insert} is at least $1+(d-1)/n$ whenever the unused background is independent of the letter. Indeed read the letters, let $P_j$ be the conditional output law given input letter $j$, and let $H_j$ be the fraction of output letters equal to $j$. The law $w$ of $W_n$ dominates each $P_j$. Thus
\[
 u(W_n)=\sum_j\mathbb E_w H_j\ge\sum_j\mathbb E_{P_j}H_j=(n+d-1)/n .
\]
The designated register contributes one correct letter for each $j$, and the remaining counts sum to $n-1$. A classical basis has $\kappa_j=0$ and attains this bound. This sharpness concerns the insertion inequality alone.

\section{From a strict error bound to exact conditional maps}\label{sec:gap}

\begin{lemma}[Inward approximation]\label{lem:in}
Under $\LT$ and $\DD$,
\begin{equation}\label{eq:chain}
 \ecmp\le\eext\le\eout\le\enear .
\end{equation}
If every state has a purification, then $\ecmp=\eext$.
\end{lemma}
\begin{proof}
The first inequality is inclusion. We adapt the inward perturbation in \cite[Lemma~4]{qr4}. For a fixed matched pair with $\dim V_X>1$ and $0<\delta<1$, use density on $XC$ to obtain a pure $\Theta_{XCF}$ with
\begin{equation}\label{eq:in}
 \Theta_{XC}=(1-\delta)\xi+\delta\chi,\qquad
 \chi\in\relint\Omega_{XC},\quad\chi_X\ne\rho=\xi_X .
\end{equation}
The prescribed set is relatively open and nonempty. Marginalization is a surjective affine map of bases, so it takes relative interiors onto relative interiors. Comparing $\psi$ with $\Theta$ and discarding $F$ costs at most $A_\psi(\delta)+\delta$ as an infimum. If $\dim V_X=1$, replacement suffices by local tomography. This proves the middle inequality. The last follows from $D_X(\rho,(1-\delta)\rho+\delta\tau)\le\delta$. With exact existence one can purify $\xi$ itself, compare to that pure extension using padding, and discard its extra system.
\end{proof}

To pass from $\eext<1$ to geometry we first enlarge the class of comparison devices to $\K$ from \eqref{eq:cones}. The product and threshold bounds have quantum precedents in \cite{mw,molina}. Its proof uses the given cone of circuits and works with restricted effects.

\begin{lemma}[Product bound]\label{lem:product}
Fix a normalized input $\psi_{XB}$ and a physical binary effect $b$ on $XC$. Put
\[
 s=\max_{K\in\K(B,C)} b((\id_X\otimes K)\psi).
\]
There exists $x_b\in C_B$ with $u_B(x_b)=s$ and
\begin{equation}\label{eq:cost}
 b((\id_X\otimes T)\psi)\le u_C T(x_b)\qquad(T\in\Q(B,C)).
\end{equation}
On $n$ copies of the input, for any joint map in $\K(B^n,C^n)$ the unnormalized mass passing the test on every site in a specified subset $J$ is at most $s^{|J|}$.
\end{lemma}
\begin{proof}
Let $\ell(T)$ be the left side of \eqref{eq:cost} and $m(T)=\max_{x\in\Omega_B}u_CT(x)$. Scaling by $m(T)$ for $T\ne0$ gives $\ell(T)\le s\,m(T)$. For an internal $\omega_B$ the section $\mathcal T=\{T\in\Q(B,C):u_CT(\omega_B)=1\}$ is compact. Indeed $\omega_B$ dominates a positive multiple of each member of a normalized basis, which bounds the image of that basis. A nonzero positive map cannot vanish at $\omega_B$. Minimax gives
\[
 \min_{x\in\Omega_B}\max_{T\in\mathcal T}\big[\ell(T)-s\,u_CT(x)\big]
 =\max_{T\in\mathcal T}\big[\ell(T)-s\,m(T)\big]\le0 .
\]
Use $x_b=sx$ at a minimizing $x$ and extend by homogeneity.

Use the unit test, whose maximum is one, outside $J$. Hold one input open, supply the other pairs, and contract the remaining outputs and references with their tests. The map left at the open port is in $\Q(B,C)$, since the joint map is a limit of rescaled events. By \eqref{eq:cost} replacing this pair and test by the input $x_b$ and a discard gives an upper bound. Repeat for every port. The resulting total mass is at most the product of the supplied masses by the joint normalization bound. The intermediate maps only needed to belong to $\Q$.
\end{proof}

\begin{proposition}[Separation under repetition]\label{prop:repeat}
Suppose a normalized $\xi_{XC}$ is outside the image of a fixed $\psi_{XB}$ under $\id_X\otimes\K(B,C)$. There is $\gamma>0$ such that for all $n$,
\begin{equation}\label{eq:exp}
 c(\psi^{\otimes n},\xi^{\otimes n})\ge1-2e^{-\gamma n}
\end{equation}
when $\psi$ is pure. In particular, $\eext<1$ implies that for every pure source and every matched extension there is
\begin{equation}\label{eq:kext}
 K\in\K(B,C)\quad\text{with}\quad(\id_X\otimes K)\psi=\xi .
\end{equation}
\end{proposition}
\begin{proof}
Strictly separate the target from the compact convex image by a real linear functional. Express that functional as a real linear combination of physical effects. Replacing each negative term $-a f$ by $a(u-f)$ for $a>0$ adds a nonnegative multiple of the unit. This preserves the strict gap because the target has mass one and all competing outputs have mass at most one. After scaling, randomization gives a physical binary effect $b$ with $p=b(\xi)>s$, where $s$ is as in Lemma~\ref{lem:product}.

Measure $b$ on all pairs after any joint channel and let $N$ count the passes. For $t>0$ expand $e^{tN}=\prod_i[1+(e^t-1)\1_{\{i\text{ passes}\}}]$. The subset bounds give
\[
 \mathbb E e^{tN}\le (1-s+s e^t)^n .
\]
For $a=(p+s)/2$, the derivative of $\log(1-s+s e^t)-at$ at zero is negative. Markov's inequality at a small positive $t$ gives an exponentially small probability of $N\ge an$. Under $\xi^{\otimes n}$ the passes are independent with probability $p$ and the same argument with $-t$ bounds the probability of $N<an$. Their difference gives \eqref{eq:exp} for a common exponent. In fact $\gamma=(p-s)^2/2$ works. For $0\le q\le1$, $\log(1-q+qe^t)-qt$ has value and slope zero at zero and second derivative at most $1/4$. Use the resulting upper bound $t^2/8$ with $t=2(p-s)$ for the upper tail and $-t$ for the lower tail. For a matched pair, product purity would bound the left side by $\eext$ for all $n$, proving \eqref{eq:kext}.
\end{proof}

The conclusion \eqref{eq:kext} is exact on the specified input. At this stage we have no event with a prescribed probability on every input. We next extract reversible changes of normalization from \eqref{eq:kext}.

\section{Lifting a conditional extension}\label{sec:filters}

Throughout this section assume $\LT$, $\DD$ and \eqref{eq:kext} for every matched pair with pure source. Write $d\theta$ for contraction of the indicated factor by $d$. When $d\in\EE_P$, this contraction is positive on every extension by approximation with rescaled physical effects. The unit $u_P$ is interior to $\EE_P$, since a spanning family of physical binary effects and their complements sum to a multiple of $u_P$.

\subsection{Marginal faces and a joint effect}

For $x\in C$ let $\face_C(x)$ be its minimal face. This consists of $y\in C$ with $y\le t x$ for some $t>0$. It is closed because it equals the intersection of $C$ with the linear span of the face, by the face property.

The next two arguments adapt the steering and double-copy constructions of \cite[Lemmas~4 and~28]{qr1}. We work with closed cones of rescaled events, and require only one marginal to be internal for the right inverse.

\begin{lemma}[Both marginal faces]\label{lem:faces}
For a pure $\Xi_{AS}$ define $L:V_S^*\to V_A$ by $L b=b\Xi$, and write $\rho=\Xi_A$, $\beta=\Xi_S$. Then
\begin{equation}\label{eq:faces}
 L(\EE_S)=\face_{C_A}(\rho),\qquad L^*(\EE_A)=\face_{C_S}(\beta).
\end{equation}
If $\rho$ is internal then $L$ is onto, and $L^*$ is an order isomorphism from $\EE_A$ onto the second face.
\end{lemma}
\begin{proof}
A physical conditional is bounded by its marginal. This proves inclusion in the displayed faces, also after rescaling and taking limits. Conversely if $0\le y\le\rho$, take an extension with two distinguishable flags recording $y$ and $\rho-y$. Apply \eqref{eq:kext} and read the first flag. The resulting row belongs to $\EE_S$ and yields $y$. Scaling gives the first equality and exchange gives the second. When $\rho$ is internal the first face spans $V_A$, so $L^*$ is injective. In particular an extreme ray of $\EE_A$ then selects a nonzero pure ray on $S$.
\end{proof}

Choose such a pure $\Xi_{AS}$ for each $A$. This is possible by $\DD$ because the interior is relatively open. The system $S$ may depend on $A$. We require no internality of $\beta$.

\begin{lemma}[Right inverse as an effect]\label{lem:inverse}
There exists $M\in\EE_{SA}$ such that, with $M(x)(y)=M(y\otimes x)$ for $x\in V_A,\ y\in V_S$,
\begin{equation}\label{eq:right}
 LM=\id_A .
\end{equation}
\end{lemma}
\begin{proof}
Take a basis of physical binary effects on $A$ with dual vectors $v_j$. Expanding in that basis gives $\Xi=\sum_j v_j\otimes y_j$ with $0\le y_j\le\beta$. Choose $t_j>0$ such that $v_j\le t_j\rho$ by internality. Although $v_j$ need not be positive, the following difference is positive by the product rule for states.
\[
 \Big(\sum_j t_j\Big)\rho\otimes\beta-\Xi
 =\sum_j\big[(t_j\rho-v_j)\otimes y_j+t_j\rho\otimes(\beta-y_j)\big]\ge0 .
\] On $A_1S_2A_3S_4$, the pure product $\Xi_{12}\otimes\Xi_{34}$ has outer marginal $\rho\otimes\beta$. Lemma~\ref{lem:faces} across the outer--inner cut gives $M$ on $S_2A_3$ producing $\Xi_{14}$. In correlation coordinates $LML=L$. Surjectivity gives \eqref{eq:right}.
\end{proof}

\subsection{Lifting through an extreme effect}

For positive vectors write $v\preceq_E w$ if $b(v)\le b(w)$ for all $b$ in the closed rescaled effect cone on the indicated system. This order can be weaker than the state-cone order.

\begin{lemma}[Conditional lifting]\label{lem:lift}
Let $d$ generate an extreme ray of $\EE_P$. Given $\xi\in C_{PY}$ and $\zeta\in C_{YA}$ with $\zeta_Y=d\xi$, there is $W\in C_{PYA}$ satisfying
\begin{equation}\label{eq:lift}
 dW=\zeta,\qquad W_{PY}\preceq_E\xi .
\end{equation}
\end{lemma}
\begin{proof}
If $d\xi=0$, take $W=0$. Otherwise rescale the data together to make $\xi$ normalized. For $\delta_j\downarrow0$ choose pure $\Theta_j$ on $PYF_j$ with
\[
 (\Theta_j)_{PY}=(1-\delta_j)\xi+\delta_j\chi_j
\]
and $\chi_j$ internal, as in \eqref{eq:in} without the inequality of marginals. The marginal on $P$ is internal. By Lemma~\ref{lem:faces}, $d\Theta_j$ is a pure ray of positive mass $w_j$. For any normalized state $\alpha_A$ the two states
\[
 \frac{d\Theta_j}{w_j},\qquad
 \frac{(1-\delta_j)\zeta+\delta_j(d\chi_j)\otimes\alpha_A}{w_j}
\]
have exactly the same $Y$ marginal. Use \eqref{eq:kext} to send the first to the second by $K_j\in\K(F_j,A)$ acting on the auxiliary.

Apply $K_j$ to $\Theta_j$ \emph{before} contracting $P$, obtaining $W_j$ on $PYA$. Then $dW_j\to\zeta$. For every $b\in\EE_{PY}$, $b\Theta_j$ is positive on $F_j$, so
\[
 b((W_j)_{PY})=u_A K_j(b\Theta_j)\le b((\Theta_j)_{PY}).
\]
In particular the masses are bounded by one. A subsequential limit in the fixed space $V_{PYA}$ gives \eqref{eq:lift}. Restore the initial scale. No compactness of the varying auxiliary systems was used.
\end{proof}

\subsection{Producing infinitely many exposed states}

We need a fixed system admitting two opposite limiting variations of an effect. This requires ruling out a theory in which every effect cone is polyhedral. For an extreme ray representative $d\in\EE_P$ and $h\in\intt\EE_P$ consider
\begin{equation}\label{eq:min}
 m(h)=\min\{h(c):c\in C_P,\ d(c)=1\}.
\end{equation}
The slice is nonempty. The cost dominates a positive multiple of $u_P$, so the minimum is positive and attained.

\begin{proposition}[Uniqueness of the minimizing state]\label{prop:many}
The minimizer $c_h$ is unique and depends continuously on $h$. If $\dim V_P>1$, its ray is exposed. For some fixed $P,d$ and a fixed physical binary test, the states $c_h/u_P(c_h)$ realize every probability in $(0,1)$.
\end{proposition}
\begin{proof}
Take a system $A$ with a binary measurement $a_0,a_1$ and states $x_i$ satisfying $a_j(x_i)=\delta_{ij}$. Use $\Xi,L,M$ from Lemma~\ref{lem:inverse} and write $\beta_i=a_i\Xi$. In particular $M(x_i)(\beta_j)=a_j(LM x_i)=\delta_{ij}$. Suppose $c_0,c_1$ minimize \eqref{eq:min}. Form
\[
 \xi=c_0\otimes\beta_0+c_1\otimes\beta_1,\qquad d\xi=\beta .
\]
Apply Lemma~\ref{lem:lift} with $Y=S$ and $\zeta=\Xi$ in the indicated order. The resulting $W$ satisfies $dW=\Xi$, $W_{PS}\preceq_E\xi$. With $m=m(h)$,
\[
 m=m\,d(W_P)\le h(W_P)\le h(\xi_P)=m .
\]
The first inequality uses $h-md\in C_P^*$ by minimization. For every physical binary effect $b$ on $SA$, the positive states $bW$ and $(u_{SA}-b)W$ sum to $W_P$. The functional $h-md$ must vanish on both. By separation $hW=m\Xi$. This argument only uses mathematical positivity of $h-md$.

For $t\in\EE_P$, take $\epsilon>0$ with $h-\epsilon t\in\EE_P$. Purity of $\Xi$ in the positive splitting of $hW$ gives $tW=t(W_P)\Xi$. Local tomography yields $W=c\otimes\Xi$ with $c=W_P$. Test $W_{PS}\preceq_E\xi$ by $t\otimes M(x_i)\in\EE_{PS}$ (by preparation, parallel composition and limits) to obtain $t(c)\le t(c_i)$ for both $i$. Equality holds at the interior point $h$. A linear functional nonnegative on a cone and zero at an interior point vanishes, proving $c_0=c=c_1$.

The zero set of $h-md$ in $C_P$ is now exactly the ray through $c_h$. For convergent costs with interior limit, the minimizers have bounded mass by comparison with a fixed feasible point. Every subsequential limit minimizes the limiting cost. This proves continuity.

To obtain the interval, now take $P=SA$ and decompose $M$ into a finite sum of extreme ray representatives of $\EE_{SA}$ using a compact base. The maps obtained by composing these summands with $L$ belong to $\Q(A,A)$ and sum to $\id_A$. Applied on the first side of $\Xi$ they split a pure state. The assignment $T\mapsto(T\otimes\id_S)\Xi$ is injective since $L$ is onto. Thus each map is a nonnegative multiple of the identity. Choose a summand $d$ with $Ld=r\id_A$, $r>0$. Then $d(\beta\otimes x_i)=r$ for both $i$.

Set $t_i=u_S\otimes a_i$ and $h=t_i+\epsilon u_P$. The feasible point $\beta\otimes x_{1-i}/r$ gives $t_i(c_h)\le\epsilon/r$, while $u_P(c_h)\ge1/\max_{\Omega_P}d$. Hence the normalized probabilities for $t_0$ approach zero and one at the respective ends. Continuity along line segments of interior costs proves the claim.
\end{proof}

\subsection{Two derivatives from the same family of maps}

\begin{proposition}[Reversible changes of normalization]\label{prop:deriv}
For every system $A$ and physical binary effect $a$ there is a real linear map $X_a$ on $V_A$ such that
\begin{equation}\label{eq:deriv}
 u_A X_a=a,\qquad \exp(t X_a)\in\Q(A,A)\quad(t\in\R).
\end{equation}
\end{proposition}
\begin{proof}
Choose a pure extension of an internal state of the system in Proposition~\ref{prop:many}. Call the new auxiliary $P$. Its closed rescaled effect cone maps onto a state cone with infinitely many exposed rays by Lemma~\ref{lem:faces}. A finitely generated cone has finitely generated images. Thus, for an internal normalized $\alpha$ on $P$, the compact base
\[
 B=\{d\in\EE_P:d(\alpha)=1\}
\]
has infinitely many extreme points.

Following the secant and generator arguments of \cite[Lemma~13 and Proposition~14]{qr1}, choose distinct extreme $d_i\to d_*$, omitting the limit, with $r_i=\|d_i-d_*\|$, $r_{i+1}/r_i\to0$ and $(d_i-d_*)/r_i\to v$ of norm one. This is obtained by taking subsequences. For $d_i^+=d_{i-1}$, $d_i^-=d_{i+1}$ and $s_i^+=r_{i-1}$, $s_i^-=r_i$ we have
\[
 (d_i^\pm-d_i)/s_i^\pm\longrightarrow\pm v,\qquad v(\alpha)=0 .
\]
Choose $y\in V_P$ with $v(y)\ne0$ and set $y_i=y-d_i(y)\alpha$. The $y_i$ are bounded, so one $c>0$ makes $\alpha\pm c y_i$ positive for all $i$.

For the specified $A,a$ take $\Xi,L,M$ from Lemma~\ref{lem:inverse}. Write $\beta_1=a\Xi$, $\beta_0=\beta-\beta_1$. On a flag system $Z$ choose normalized $z_0,z_1$ and a binary effect $b$ with $b(z_j)=j$. Put $\gamma=(z_0+z_1)/2$ and form the state on $PZS$
\[
 \xi_i=\alpha\otimes\gamma\otimes\beta_0+
 \tfrac12\big[(\alpha+c y_i)\otimes z_1+
             (\alpha-c y_i)\otimes z_0\big]\otimes\beta_1 .
\]
The two signs ensure normalization and $d_i\xi_i=\gamma\otimes\beta$. Lemma~\ref{lem:lift} yields $W_i$ on $PZSA$ with
\[
 d_iW_i=\gamma\otimes\Xi,\qquad (W_i)_{PZS}\preceq_E \xi_i .
\]
Define linear maps of the effect variable by
\[
 T_i(d)x=2(d\otimes b\otimes M(x)\otimes\id_A)W_i .
\]
The joint effect $M$ contracts $S$ with the open input $x$. Hence $T_i(d)\in\Q(A,A)$ for $d\in\EE_P$, by circuit composition and limits. Equation~\eqref{eq:right} gives $T_i(d_i)=\id_A$. Since $M(x)\in\EE_S$ on positive inputs and $M(x)(\beta_1)=a(x)$, the tested inequality yields
\begin{equation}\label{eq:tangentbound}
 u_A T_i(d)\le u_A+c\,d(y_i)a\qquad(d\in B).
\end{equation}
The positive outputs on normalized input states are uniformly bounded for $d\in B$. Both bases span, so a subsequence of the $T_i$ converges as linear maps $V_P^*\to\operatorname{End}(V_A)$, say to $T$.

Write $Y=T(v)$. Along this same subsequence
\[
 \frac{T_i(d_i^\pm)-\id_A}{s_i^\pm}\longrightarrow\pm Y .
\]
Since $d_i^\pm(y_i)=(d_i^\pm-d_i)(y)$, the two inequalities in \eqref{eq:tangentbound} force $u_A Y=c\,v(y)a$. For $t>0$, taking the $\lfloor t/s_i^\pm\rfloor$th powers gives $\exp(\pm tY)$ in the closed cone $\Q$. Indeed the logarithm of $\id_A+s_i^\pm(\pm Y+o(1))$ is $s_i^\pm(\pm Y+o(1))$. Division of $Y$ by $c\,v(y)$ proves \eqref{eq:deriv}.
\end{proof}

\section{Identifying the state and operation cones}\label{sec:geometry}

Here are the geometric inputs from \cite{qr1}. We specify them because the physical assumptions used to reach them differ from those of exact purification.
\begin{enumerate}
\item For a proper cone, a subgroup of its automorphisms acts transitively on the interior if and only if its pullbacks act transitively on the dual interior \cite[Lemma~7]{qr1}.
\item Let a proper cone $C$ have a homogeneous square $K$ in the ordinary real tensor product, invariant under exchange. Suppose $x\otimes y\in K$ and $f\otimes g\in K^*$ whenever $x,y\in C$ and $f,g\in C^*$. If a transitive subgroup on $\intt C$ lifts by $g\otimes\id$ to automorphisms of $K$, then $C$ is a finite direct sum of complex positive semidefinite cones \cite[Theorem~16]{qr1}.
\item If all system cones, including composites, are trace-normalized full complex matrix cones, then local tomography, product purity and positivity of products of dual rows allow a simultaneous choice of product coordinates up to unitary conjugations \cite[Lemma~25]{qr1}.
\end{enumerate}

\begin{theorem}[Geometry from matched extensions]\label{thm:geom}
Under $\LT$ and $\DD$, condition \eqref{eq:kext} for every matched pair with pure source implies quantum geometry and
\[
 \EE_A=C_A^*,\qquad \Q(A,B)=\CP(A,B)
\]
on every system and pair of systems. In particular $\eext<1$ suffices.
\end{theorem}
\begin{proof}
As in \cite[Theorem~15]{qr1}, for each $A$ let $G_A$ consist of the invertible maps $g$ such that $g,g^{-1}\in\Q(A,A)$. This is a relatively closed subgroup of $\mathrm{GL}(V_A)$ preserving $C_A$ in both directions. Take a basis $a_j$ of physical effects and use the generators of Proposition~\ref{prop:deriv}. The derivative of
\[
 (t_j)_j\longmapsto u_A\exp(t_1X_{a_1})\cdots\exp(t_m X_{a_m})
\]
at zero has columns $a_j$. Thus the orbit $u_A G_A$ is open in the dual interior. It is also relatively closed. Indeed, if $u_Ag_j$ has an interior limit, there are $0<c<C$ with $c u_A\le u_Ag_j\le C u_A$. The same inequalities after composition with $g_j^{-1}$ bound $u_Ag_j^{-1}$ above by $u_A/c$. Both maps and inverses are bounded on a normalized basis. Taking a common subsequence gives mutually inverse limits in $\Q$. Connectedness proves transitivity. All the orbit rows belong to $\EE_A$, hence $\EE_A=C_A^*$ by closure.

The first geometric input gives primal transitivity on every system. In particular $C_{AA}$ is homogeneous. Products of elements of $C_A^*$ are positive on $C_{AA}$ by approximation with rescaled physical effects. Every $g\in G_A$ and its inverse lift to the square by parallel composition. Thus the second input gives a direct sum of complex matrix cones.

\paragraph{Excluding extra summands.}
For the linear projection $\Pi_i$ onto summand $i$ put $u_i=u_A\Pi_i$. A linear combination $Y_i$ of the generators has $u_A Y_i=u_i$, and $\exp(tY_i)\in G_A$ for all real $t$ by the product formula for exponentials. This continuous path preserves each summand, since the normalized extreme rays of the summands form the finitely many connected components of the pure-state set. On summand $i$, differentiation gives $u_A\exp(tY_i)=e^t u_A$. On the others the unit is unchanged.

Consequently $e^{-t}\exp(tY_i)$ tends to zero on the other summands as $t\to+\infty$. On summand $i$ it is a one-parameter group preserving the compact normalized base. The group of base automorphisms is compact, by the same basis bound for maps and inverses. Denote this restriction by $R(t)$. Choose strictly increasing integers $k_j$ so that $R(k_j)$ converges. Then $k_{2j}-k_j\ge j$ and $R(k_{2j}-k_j)=R(k_{2j})R(k_j)^{-1}\to I$. Hence the projection $\Pi_i$ onto summand $i$ belongs to $\Q(A,A)$.

Apply the projections to the first side of a pure $\Xi_{AS}$ of internal first marginal. The positive terms $(\Pi_i\otimes\id_S)\Xi$ sum to $\Xi$. Each nonzero term must be proportional to $\Xi$, but their first marginals lie in disjoint summands and internality makes every one nonzero. There is only one summand.

\paragraph{Products and operations.}
A unit $\Tr(H\,\cdot)$ with $H>0$ is converted to trace by $x\mapsto H^{1/2}xH^{1/2}$. Apply the third geometric input and the Bell contraction of \cite[Lemma~6]{qr3}. In these coordinates let $\Phi_{AA'}$ be the normalized maximally entangled projector on $A$ and a copy $A'$, and let $d$ be the matrix size of $A$. Every $F\in\Q(A,B)$ has positive normalized-convention Choi operator $J_F=(F\otimes\id_{A'})\Phi_{AA'}$, hence is completely positive \cite{choi}. Conversely for any completely positive $F$ the vector $J_F$ is preparable up to scale. The Bell projector belongs to the full closed effect cone. Contracting in the same basis gives
\[
 d^2\Tr_{A'A}\big[(I_B\otimes\Phi_{A'A})(J_F\otimes x)\big]=F(x) .
\]
This places $F$ in $\Q(A,B)$. No success weight for the contraction has been assumed.
\end{proof}

The theorem determines a cone of maps. Passing from that cone to normalized instruments requires an additional argument, since different rescalings of the same map carry different operational information.

\section{Heralded simulation of gates and instruments}\label{sec:metric}

For this section suppose the state spaces and tensor products have quantum geometry. We allow restricted operations. Every physical event is completely positive by the Choi test, and the available binary effects are a subset of $[0,I]$. All density matrices of the specified types are available as preparations.

For instruments $\mathcal M,\mathcal N:A\to B$ with the same labels, put
\[
 \dref(\mathcal M,\mathcal N)=
 \sup_{R,\,\rho\in\Omega_{AR}}\frac12\sum_i
 \big\|((M_i-N_i)\otimes\id_R)\rho\big\|_1 .
\]
Use $\delta_0$ for the same distance with only the trivial reference. Let $\eref$ and $e_0$ denote, respectively, the supremum over ideal finite instruments of the infimum of these distances to physical instruments. These are mathematical trace distances even when the corresponding optimal test is unavailable. For a unitary channel $U$ on any given system, define
\[
 \Favg(\Lambda,U)=\int\langle Ux|\Lambda(|x\rangle\langle x|)|Ux\rangle\,dx,\qquad
 \eav=\sup_U\inf_{\Lambda}\big(1-\Favg(\Lambda,U)\big),
\]
where $dx$ is normalized Haar measure on unit vectors and $\Lambda$ ranges over physical channels. We use $U$ for the unitary and for its conjugation channel.

\begin{theorem}[Heralding and simulation]\label{thm:metric}
For any such restriction of the quantum operations closed under the stated circuits,
\begin{equation}\label{eq:metric}
 \boxed{\displaystyle \ecmp=\eav=e_0=\eref=1-\hs .}
\end{equation}
For an ideal instrument $\mathcal M$ of input matrix size $d$,
\begin{align}
 \inf_{\mathcal N}\delta_0(\mathcal M,\mathcal N)
    &\le(1-h(\mathcal M))(1-1/d),\label{eq:dim0}\\
 \inf_{\mathcal N}\dref(\mathcal M,\mathcal N)
    &\le(1-h(\mathcal M))(1-1/d^2).\label{eq:dimref}
\end{align}
The equality in \eqref{eq:metric} is uniform over systems of unbounded size.
\end{theorem}

\subsection{Keeping one randomly chosen input}

A joint simulator can correlate all its outputs. We use an informationally complete test on the other outputs to turn a lower bound on overlap into a success branch. Randomly retaining one subsystem is used in adversarial state verification \cite{zh} and, for gates, in \cite[Section~II.C]{zeng}. Here we need a physical instrument on an open input with a restricted readout. We retain the unnormalized success map and its failure partner, preserving a lower bound on the success probability.

\begin{lemma}[Sampling a gate]\label{lem:sample}
Let $U$ be a unitary on $A$, $\Phi$ the normalized maximally entangled projector on $A'A$, and $\phi=(\id\otimes U)\Phi$. For each $n\ge2$ let $\Lambda_n$ be a physical channel on $A^n$ and set
\[
 P_n=\phi^{\otimes n},\qquad \sigma_n=(\id\otimes\Lambda_n)\Phi^{\otimes n}.
\]
Either of the following bounds along a subsequence tending to infinity implies $h(U)\ge p$ for $0\le p\le1$.
\[
 \limsup_n D(\sigma_n,P_n)\le1-p,\qquad
 \liminf_n\Tr(\sigma_n P_n)\ge p .
\]
\end{lemma}
\begin{proof}
Work throughout along the subsequence in the hypothesis. Take a finite physical informationally complete measurement $(b_j)$ on $A'A$ by randomizing a spanning list of binary tests and retaining the choice. Put $q_j=b_j(\phi)$. On all $n$ output pairs measure this same measurement separately. For the empirical frequency vector $\hat q$ accept with probability
\[
 w_n(\hat q)=\max\{0,1-\|\hat q-q\|_1/\tau_n\},\qquad \tau_n=n^{-1/4}.
\]
This defines a physical effect $E_n$. The rejection probability $\eta_n=1-\Tr(E_nP_n)$ tends to zero, since for independent samples the mean frequency error is $O(n^{-1/2})$. Let $c_n=\Tr(E_n\sigma_n)$. Under the distance bound $\liminf c_n\ge p$. For the overlap bound insert $I=E_n+(I-E_n)$ into $\sigma_n^{1/2}P_n$ and apply the Hilbert--Schmidt norm inequality to obtain
\begin{align*}
 \sqrt{\Tr(\sigma_nP_n)}
 &\le \|\sigma_n^{1/2} E_n^{1/2}\|_2\,\|E_n^{1/2}P_n\|_\infty
       +\|\sigma_n^{1/2}(I-E_n)^{1/2}\|_\infty\,\|(I-E_n)^{1/2}P_n\|_2\\
 &\le\sqrt{c_n}+\sqrt{\eta_n}.
\end{align*}
This also gives $\liminf c_n\ge p$.

Now choose $i$ uniformly at random, leave input $i$ open, and prepare all other pairs locally. Apply $\Lambda_n$, measure only the $n-1$ complete pairs and accept with probability $w_n(\hat q_{-i})$ using their frequency vector. Return output $i$ on either branch. Denote this physical binary instrument by $(K_n,F_n)$. Feeding half of $\Phi$ to the open input gives success substate $z_n=(\id\otimes K_n)\Phi$.

To compute its readout distribution one may also measure the remaining pair. If $J_i$ denotes its measurement result in the full joint law, then
\[
 b_j(z_n)=\frac1n\sum_i\mathbb E\big[\1_{\{J_i=j\}}w_n(\hat q_{-i})\big].
\]
Replacing $\hat q_{-i}$ by $\hat q$ changes the resulting vector by at most $2/(n\tau_n)$ in $\ell^1$, since removing one observation changes frequencies by at most $2/n$. The new vector is $\mathbb E[\hat q\,w_n(\hat q)]$, within $\tau_n$ of $c_n q$ in $\ell^1$. These two bounds are deterministic estimates averaged over the joint law. They require no independence of $\sigma_n$.

Take a subsequence on which $c_n\to c\ge p$ and the binary instruments converge on the fixed system. The readout map on this fixed pair has a bounded linear left inverse. Thus $\|z_n-c_n\phi\|_1\le C(\tau_n+2/(n\tau_n))$ with $C$ independent of $n$, and $z_n\to c\phi$. By Choi injectivity the limiting success map is $cU$. The failure map has converged in the same instrument, proving the assertion.
\end{proof}

\subsection{From a gate to every finite instrument}

\begin{proof}[Proof of Theorem~\ref{thm:metric}]
First,
\begin{equation}\label{eq:gateinf}
 \hs=\inf_U h(U).
\end{equation}
To see the nontrivial inequality, let $K_{ij}$ be Kraus operators for branch $i$ of $\mathcal M$. Choose perfectly distinguishable pure flags represented by unit vectors $f_i$ and readable by one physical measurement. They exist by taking pure components of distinguishable states and forming tensor powers. The flags are orthogonal in quantum coordinates. With orthonormal environment vectors $e_{ij}$ the map
\[
 x\longmapsto\sum_{i,j}K_{ij}x\otimes e_{ij}\otimes f_i
\]
is an isometry. Use a register containing the input, output, flags and sufficiently many copies of a nontrivial type for the environment. Initialize the unused inputs in a pure product and fix the unused outputs on the image, including the old input, to pure blanks. The prescribed isometry on that subspace extends to a unitary of the whole register. A heralded implementation of this unitary gives one of $\mathcal M$ by reading flags on success and discarding. On failure keep $B$, discard everything else and report the failure label. These circuit operations persist under limits. No additional system size has been postulated.

Let $p=h(\mathcal M)$. On failure discard the output and prepare the classical and quantum output of $\mathcal M$ on $I/d$, using randomization and state preparations. This is possible without access to $\mathcal M$ as a device. The probabilities and conditional output states on this one input specify the preparation. Since $F^*(I_B)=(1-p)I_A$, we have $\Tr_B[(F\otimes\id_R)\rho_{AR}]=(1-p)\rho_R$. Hence even with a reference the resulting limiting instrument is
\[
 \mathcal N=p\mathcal M+(1-p)\mathcal M\circ\mathcal D,\qquad
 \mathcal D(x)=\Tr(x)I/d .
\]
The largest trace distance of a state from $I/d$ is $1-1/d$. With a reference, write $\mathcal D$ mathematically as the uniform mixture of the $d^2$ shift-and-phase conjugations, including the identity. Convexity bounds the distance to the identity channel by $1-1/d^2$. Trace-norm contraction for the channel with a classical output label gives \eqref{eq:dim0}--\eqref{eq:dimref}. Approximating the limiting instrument suffices for the infima. The distance with references is continuous since the bound on the Schmidt rank of a pure input permits a reference of size $d$, and mixtures follow by convexity.

It follows that $\eav\le e_0\le\eref\le1-\hs$. The first inequality uses the test onto the ideal pure output for each pure input. Also $\ecmp\le\eref$ because two purifications of the same marginal can be matched by an ideal channel on the auxiliary, and every physical binary test is bounded by trace distance.

For the reverse bounds fix a unitary $U$ of size $d\ge2$ and apply Lemma~\ref{lem:sample} to its tensor powers. For each $n$ the Choi comparison is one of the pairs defining $\ecmp$. Channels within $1/n$ of the infimum give $h(U)\ge1-\ecmp$. Independently choose near optimizers for the average gate fidelity on the same powers. For $s=d^n$ we have \cite{nielsen}
\[
 \Favg(\Lambda_n,U^{\otimes n})=\frac{s\Tr(\sigma_nP_n)+1}{s+1}.
\]
Indeed the Haar average of $|\langle x|L|x\rangle|^2$ is
$(\Tr L^*L+|\Tr L|^2)/(s(s+1))$ by the symmetric second moment. Sum over the Kraus operators of the channel followed by the ideal inverse. Thus the second part of the sampling lemma gives $h(U)\ge1-\eav$. The size-one case is immediate. Taking infima over $U$ in \eqref{eq:gateinf} proves \eqref{eq:metric}.
\end{proof}

\section{Completing the error identity}\label{sec:end}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Theorem~\ref{thm:selection} and Lemma~\ref{lem:in} give
\begin{equation}\label{eq:sandwich}
 \lim_n\eeq(n)=\est=\eext,\qquad
 \ecmp\le\eext\le\eout\le\enear\le1 .
\end{equation}
If $\eext=1$ this already proves \eqref{eq:main}. We show that $\eext<1$ is equivalent to conditions 2 and 3 of the theorem and forces equality in the remaining comparisons.

Suppose $\eext<1$. Proposition~\ref{prop:repeat} and Theorem~\ref{thm:geom} yield quantum geometry and $\Q=\CP$. Spectral purification gives a pure extension on a copy for every state. Lemma~\ref{lem:in} now gives $\ecmp=\eext$. Conversely, exact existence and $\ecmp<1$ imply $\eext<1$ by that same lemma. Theorem~\ref{thm:metric} gives $\hs=1-\ecmp>0$ in the reconstructed geometry. If condition 3 is assumed directly, pure extensions exist and Theorem~\ref{thm:metric} gives $\ecmp<1$, hence again $\eext<1$.

It remains to pass from coincidence to arbitrarily small marginal mismatch. On a fixed $X$ choose a basis and a copy $X'$. Write $P_\rho$ for the projector onto
\[
 |v_\rho\rangle=(\sqrt{\rho}\otimes I)\sum_j |j\rangle\otimes|j\rangle .
\]
It is a purification of $\rho$. On the compact state space the square-root map is continuous, and $D_X$ induces its usual topology. Therefore
\[
 \omega_X(t)=\sup_{D_X(\rho,\sigma)\le t}\tfrac12\|P_\rho-P_\sigma\|_1
 \longrightarrow0\qquad(t\downarrow0).
\]
Given $\psi_{XB},\phi_{XC}$ with marginals $\rho,\sigma$, there are ideal channels $S:B\to X'$ and $T:X'\to C$ with
\[
 (\id_X\otimes S)\psi=P_\rho,\qquad
 (\id_X\otimes T)P_\sigma=\phi .
\]
For each matched pair, use an isometry on the auxiliary Schmidt support and send the orthogonal complement to a fixed state. Trace-distance contraction shows that the ideal composite $TS$ has error at most $\omega_X(t)$. Approximate this \emph{one channel} by a physical channel to reference error at most $\eref+\eta$. Hence
\[
 m_X(t)\le \eref+\omega_X(t)
\]
after $\eta\downarrow0$. The modulus is independent of both auxiliaries. Take $t\downarrow0$ at this fixed $X$, then the supremum over $X$. Since $\eref=\ecmp$ by Theorem~\ref{thm:metric}, the inequalities in \eqref{eq:sandwich} collapse to equality. The disk theories of \cite[Theorem~1]{qr4} have $\DD$ and exact comparison at equality but lack purifications for some states. By the equivalence just proved they have $\ecmp=0$ and $E=1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ends}]
When $E=0$ every $h(\mathcal M)$ equals one, and the failure map is zero. Conversely availability in closure gives $\hs=1$ by adjoining a zero failure outcome. 

Fix a pure source and an $m$-term ensemble of its marginal, omitting zero terms. Partition $[0,1]$ into intervals of lengths $u_X(x_i)$, carrying the states $x_i/u_X(x_i)$. Cut the same interval into $n$ equal cells. Integrating the state over each cell gives an equiprobable ensemble. Assign each cell to one intersecting original interval and merge the corresponding measurement outcomes. This cannot increase the labelled error, since any final test pulls back to the finer labels. At most $m-1$ cells straddle an internal boundary. On each such cell relabelling changes the score of any test by at most $1/n$. Thus the error for the original ensemble is at most the fine error plus $(m-1)/n$. Take $n$ arbitrarily large within the set for this source and the fine error arbitrarily small. This yields $\est=0$ without a common set of label counts.

Exact comparison at equality gives $\ecmp=0$. If $E<1$ then $E=0$ and exact purification has been recovered. We spell out why actual instruments follow in this case, as in \cite[Proposition~26]{qr1}. For an ideal instrument on $A$ with output $B$, prepare the extension of $I/d$ on the reference copy $A'$ given by
\[
 \xi_{A'BZ}=\sum_i(\id_{A'}\otimes M_i)\Phi_{A'A}\otimes z_i ,
\]
with physically readable flags $z_i$. Purify this state and apply actual comparison to the input $\Phi_{A'A}$, using the padding of Section~\ref{sec:setting}. Discard the extra purifying system and read the flags. The Choi substates of this physical test agree with those of the prescribed instrument, so all branches are actual. If $E=1$, exact purification of every state would instead imply condition 2 of Theorem~\ref{thm:main}, a contradiction.
\end{proof}

Thus perfect comparison on the pairs already present in a theory can coexist with a maximal limiting error. The strict bound is a condition on a whole family of systems. We next give two ways to see why both the family and the closure convention matter.

\section{Uniformity, sharpness and finite circuits}\label{sec:bounds}
\subsection{A strict bound on one retained system is automatic}
The next proposition uses $\LT$ alone. The state prepared by the replacement channel may depend on the target, but must work for every final test of that target.
\begin{proposition}[Domination on physical tests by one product state]\label{prop:fixed}
For a normalized state $\phi_{XC}$ write $s=\phi_X$ and let $r$ be the rank of the real linear map
$L:V_X^*\to V_C$, $Lg=(g\otimes\id_C)\phi$. There is a single normalized $\nu_C$ such that
\begin{equation}\label{eq:rank}
 f(\phi)\le r\, f(s\otimes\nu_C)\qquad(f\in\widehat E_{XC}).
\end{equation}
Thus for a source with marginal $\rho$, even discarding its auxiliary and preparing a suitable state gives error at most $1-1/r+D_X(\rho,s)$ against this target. In particular,
\begin{equation}\label{eq:perX}
 \boxed{\displaystyle
 m_X(t)\le\min\{1,1-1/\dim V_X+t\},\qquad
 \lim_{t\downarrow0}m_X(t)<1 .}
\end{equation}
The coefficient $r$ in \eqref{eq:rank} cannot be decreased in general. The constant at $t=0$ in \eqref{eq:perX} is optimal for every $\dim V_X=d^2$ with $d\ge2$.
\end{proposition}
\begin{proof}
Fix a physical binary effect $f$ and put $c=\max_{\nu\in\Omega_C} f(s\otimes\nu)$. Consider the real linear map on $V_X^*$ defined by
\[
 (Sg)(x)= f(x\otimes Lg).
\]
For $g\in\widehat E_X$, the vector $Lg$ is positive of normalization $g(s)$. Hence $Sg\in\widehat E_X$ by preparation and composition, and
\[
 (Sg)(s)\le c\,g(s),\qquad
 \max_{x\in\Omega_X}|(Sg)(x)|\le g(s).
\]
Iterating gives $\|S^n g\|\le c^{n-1}g(s)$ for $n\ge1$ in the displayed supremum norm. A basis of physical effects therefore bounds the spectral radius of $S$ by $c$. This also handles a boundary $s$ and gives $S^2=0$ if $c=0$.

The rank of $S$ is at most $r$ and $\operatorname{Tr}S=f(\phi)$. Indeed for a basis $x_i$ of $V_X$ and its dual $g_i$ we have $\phi=\sum_i x_i\otimes Lg_i$ by local tomography. Summing $(Sg_i)(x_i)$ gives the trace. There are at most $r$ nonzero eigenvalues with algebraic multiplicity, so $f(\phi)\le r c$.

It remains to make the prepared state independent of $f$. On the compact convex closure of the binary effects and the compact convex set $\Omega_C$, use minimax \cite{sion} for the affine payoff $r f(s\otimes\nu)-f(\phi)$. For each $f$ its maximum over $\nu$ is nonnegative by the trace bound and continuity. Thus one $\nu$ makes it nonnegative for every $f$. Scaling and taking limits gives \eqref{eq:rank}. This inequality is in the order tested by physical effects. It need not give a positive difference in the state cone.

For binary $f$ the advantage $f(\phi)-f(s\otimes\nu)$ is at most $1-1/r$. The complement covers the opposite sign. Replacing $s$ by $\rho$ costs at most $D_X(\rho,s)$, proving the error estimate. A maximally entangled quantum state on two $d$-level systems has $r=d^2$, and its own projector has probability $1/d^2$ on $(I/d)\otimes\nu$ for every $\nu$. This proves sharpness of \eqref{eq:rank}.

To see sharpness for channel comparison, fix $d$ and use distinct elementary quantum wire types $X,C,B_1,B_2,\ldots$ of Hilbert dimension $d$. Permit all state preparations, routing preserving wire type, discarding, and arbitrary destructive quantum measurements on registers of $X,C$ wires. On each $B_j$ permit only a destructive informationally complete measurement with effects
\[
 (1-\varepsilon_j)I/M+\varepsilon_j F_i,\qquad i=1,\ldots,M,
\]
where $(F_i)$ is an informationally complete quantum measurement and $0<\varepsilon_j\le1$ decreases to zero. The label of the mixture is unavailable. Use finite adaptive circuits and randomization. The unrestricted $X$ readout gives a bit and products of the local measurements separate states, so $\LT$ holds. All quantum state spaces are present.

Use maximally entangled states on $XB_j$ and $XC$ as source and target. No $B_j$ wire can be routed directly into type $C$. At its first measurement, the input-independent part of the readout leaves $X$ in $I/d$ independent of the output. Discarding has the same effect. Thus the target projector has acceptance at most $\varepsilon_j+(1-\varepsilon_j)/d^2$ on any channel output. It is a physical test on $XC$. Taking $j\to\infty$ gives $m_X(0)\ge1-1/d^2$ in this single theory. The upper bound just proved gives equality.
\end{proof}

\subsection{A family attaining both simulation bounds}

\begin{proposition}[Every intermediate error]\label{prop:noise}
For each $0<\epsilon<1$ there is a theory satisfying $\LT$ and $\DD$ with all quantum states and $E=\epsilon$. For every $d\ge2$ the same theory has a unitary target $S_d$ attaining both bounds \eqref{eq:dim0} and \eqref{eq:dimref}. Its success probability in operational closure is $h(S_d)=1-\epsilon$. No finite circuit in the theory heralds $S_d$ exactly with positive probability.
\end{proposition}
\begin{proof}
Write $\lambda=1-\epsilon$. Besides a two-level flag type introduce an elementary type $Q_d$ for each matrix size $d\ge2$, including a $Q_2$ distinct from the flag. All states on every register are available. A register is a finite list of complete wires. Routing preserves types and does not split elementary wires. Allow discarding, destructive computational readout of flags, classical control and, for each unitary $U$ on a register of size $D$, the channel
\begin{equation}\label{eq:noisy}
 \Lambda_U(x)=\lambda UxU^*+\epsilon\,\Tr(x) I_D/D .
\end{equation}
There is no accessible label distinguishing the two terms. Take finite circuits generated by these rules, including finite randomization. In particular there is no direct readout of a $Q_d$ wire.

Preparing a zero flag, applying a noisy controlled flip for a rank-one projector $P$ on the input, and reading the flag implements the effect $\lambda P+\epsilon I/2$. These effects span. The theory is a restriction of ordinary matrix circuits, hence $\LT$ holds and every state is purifiable. Any pair on a doubled type used in $\ecmp$ is related by an ideal unitary on the auxiliary. The corresponding noisy unitary gives $\ecmp\le\epsilon$. Theorem~\ref{thm:main} yields $E=\ecmp\le\epsilon$.

Let $S_d$ be conjugation by the cyclic basis shift on $Q_d$. Test a physical channel against this target in two ways. On uniformly distributed basis inputs score the correct shifted letter. On half of a maximally entangled pair score the ideal shifted Choi projector. Both tests are mathematical witnesses for trace distance. Until the first operation other than routing touches the input wire, the circuit history is independent of that input. An untouched wire returned as output scores zero on both tests since the shift has zero diagonal and zero trace. If the input is discarded, the two scores are $1/d$ and $1/d^2$. The replacement term of the first noisy gate also loses the input, even for a joint gate with auxiliary wires. The remaining term contributes at most one. Averaging the histories bounds the scores by $\lambda+\epsilon/d$ and $\lambda+\epsilon/d^2$, respectively. The noisy shift attains the resulting distance bounds by the depolarization argument of Theorem~\ref{thm:metric}. Thus
\[
 \inf_\Lambda\delta_0(S_d,\Lambda)=\epsilon(1-1/d),\qquad
 \inf_\Lambda\dref(S_d,\Lambda)=\epsilon(1-1/d^2).
\]
Letting $d$ increase gives $\eref\ge\epsilon$. By \eqref{eq:metric} equality holds and $\hs=\lambda$. The bounds \eqref{eq:dim0}--\eqref{eq:dimref} then force $h(S_d)=\lambda$ for each $d$.

One can see the limiting success branch directly. Append $k$ zero flags and apply \eqref{eq:noisy} on the enlarged register for the shift tensored with the flag identity. Accept only the all-zero flag string. The resulting success map is
\[
 \lambda S_d+\epsilon\,2^{-k}\mathcal D_d,\qquad
 \mathcal D_d(x)=\Tr(x)I_d/d .
\]
The failure branch converges to $\epsilon\mathcal D_d$.

Finally, suppose a finite circuit had success map $pS_d$ with $p>0$. Its Choi operator has rank one. Every term of any positive decomposition of this operator must be on the same ray or zero. Refine the successful operation mathematically by histories up to first contact with the unknown wire and then split that first noisy channel into its two terms. A term losing the input gives a map $x\mapsto\Tr(x)\omega$, which must vanish since $d\ge2$. On a register of size $D$, $\mathcal D_D-D^{-2}\operatorname{Ad}_U$ is completely positive, as is seen by the uniform shift-and-phase expansion followed by conjugation by $U$. Composing with the same preprocessing and successful continuation, including spectators, preserves this order. Thus vanishing of the replacement term forces the unitary term to vanish too. An untouched successful wire can only give a multiple of the identity channel, also excluded. This contradicts $p>0$.
\end{proof}

\section{Discussion}

Increasing the label count transfers correlations with vanishing loss. Repetition then forces exact conditional maps in a rescaled cone. Recovering their operational probability requires a separate argument with normalized instruments. Under $\LT$ and $\DD$ we obtain the following cases.
\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}p{.155\linewidth}p{.38\linewidth}p{.393\linewidth}@{}}
\toprule
Error & States and comparisons & Finite instruments \\
\midrule
$E=0$ & Quantum geometry, purification on a copy and $\ecmp=0$. &
All ideal instruments belong to operational closure. Exact physical comparison also gives actual instruments. \\
\addlinespace[.3em]
$0<E<1$ & Quantum geometry and purification on a copy persist. Exact comparison fails since $\ecmp=E$. &
The optimal uniform success probability in closure is $1-E$. In Proposition~\ref{prop:noise} no finite circuit exactly heralds the shift with positive probability. \\
\addlinespace[.3em]
$E=1$ & A state may lack any purification even if $\ecmp=0$. If all states are purifiable, then $\ecmp=1$. &
If quantum geometry is given, $\hs=0$. Without that geometry the quantum benchmark need not be defined. \\
\bottomrule
\end{tabular}
\end{center}
Two finite-size questions remain. Equation~\eqref{eq:fixedloss} gives no rate uniform in the output type. Likewise, estimates on a fixed list of gates do not supply the bounds on arbitrarily large tensor powers used in Lemma~\ref{lem:sample}. Which controls on larger registers would suffice?
\clearpage
\appendix
\section{Independent copies of one resource per output type}\label{app:iid}
For a fixed quantum dimension and maximally entangled resource pairs, probabilistic port-based teleportation has failure of order $n^{-1/2}$ \cite[Theorem~1.3]{asymp}. Our aim here is a cone inequality for any internal marginal admitting a pure extension. Independence concerns the physical resource. The auxiliary background in the inequality may be correlated.

Assume $\LT$. Suppose only that for each $C$ there is a pure resource $\Gamma_{CF}$ with an internal first marginal $\sigma$. Fix one such resource for each type. This section shows that the first three errors in \eqref{eq:main} still coincide under this weaker existence hypothesis. The proof of quantum geometry continues to use $\DD$ in Lemma~\ref{lem:lift}.
\begin{theorem}[Independent copies of one pure resource]\label{thm:iid10}
For every $n\ge2$ there exist a normalized separable background $B_{n-1}'$ on $C^{n-1}$ and $p_n>0$, depending only on $C,\sigma,n$, with $1-p_n=O_C(n^{-1/2})$, such that for all $X$ and normalized $\xi_{XC}$ of marginal $\rho$,
\begin{equation}\label{eq:iid10}
 \frac{p_n}{n}\sum_{i=1}^n \xi_{XC_i}\otimes (B_{n-1}')_{C^{\ne i}}
 \ \le\ \rho\otimes\sigma^{\otimes n}.
\end{equation}
The order is in the actual joint state cone. Consequently the selection experiment \eqref{eq:score} needs only the resource $\Gamma^{\otimes n}$, with auxiliary $F^n$ and a common positive residual. Let $g_n^{\rm iid}$ denote the supremum of $P-Q$ in \eqref{eq:score} restricted to these product resources, with all other choices free. For every matched pair $\psi_{XB},\xi_{XC}$ with pure source,
\begin{equation}\label{eq:iiderr10}
 c(\psi,\xi)\le g_n^{\rm iid}+1-p_n,\qquad
 \lim_n g_n^{\rm iid}=\lim_n e_{\rm eq}(n)=e_{\rm st}=e_{\rm ext}.
\end{equation}
The constant in the first inequality is for the fixed output $C$ of the pair. No uniform bound in $C$ is required. The limits hold along every unbounded set of label counts. With $\DD$, Theorem~\ref{thm:main} therefore applies to the limiting score gaps with these fixed resources.
\end{theorem}
\begin{proof}
Choose a basis of normalized states $z_1,\ldots,z_l$ whose uniform mean is $\sigma$. Such a basis is obtained by choosing a sufficiently small centered simplex in the affine normalization hyperplane about $\sigma$. Write $\pi_j=1/l$ and $\sigma=\sum_j\pi_j z_j$. The proof also works for arbitrary positive weights. Let $a_j$ be the dual basis and $x_j=(\id_X\otimes a_j)\xi$. As in Lemma~\ref{lem:count}, by expansion in physical binary effects there are fixed $b_j\ge0$ with
\[
 \sum_j x_j=\rho,\qquad -b_j\rho\le x_j\le b_j\rho.
\]
Put $L=1+\max_j b_j/\pi_j$ and $H=2L\sum_j b_j/\pi_j$. For a count vector $h$ of total size $r\ge1$, let $P_r(h)$ denote the multinomial probability with weights $\pi$. Let $Z_h$ be the normalized permutation average of the product with these counts, as in Section~\ref{sec:select}. Define
\[
 w_r(h)=\frac{1}{1+L\|h/r-\pi\|_1},\qquad
 \widetilde B_r=\sum_{|h|=r}P_r(h)w_r(h)Z_h,\qquad
 \mu_r=u(\widetilde B_r).
\]
All these backgrounds are positive combinations of product states. Also $\mu_r>0$ and, by the variance of multinomial counts and Cauchy--Schwarz,
\begin{equation}\label{eq:mass10}
 1-\mu_r\le L\,\mathbb E\|h/r-\pi\|_1
 \le \frac{L}{\sqrt r}\sum_j\sqrt{\pi_j(1-\pi_j)}.
\end{equation}

Apply the insertion rule of Lemma~\ref{lem:count} to $b=P_{n-1}w_{n-1}$. The coefficient on $Z_h$ is
\[
 P_n(h)\sum_{j:h_j>0}\frac{h_j}{n\pi_j}w_{n-1}(h-e_j)x_j,
\]
since $P_{n-1}(h-e_j)=P_n(h)h_j/(n\pi_j)$. For $d_h=\|h/n-\pi\|_1$, the order bounds give
\[
 \sum_j\frac{h_j}{n\pi_j}x_j
 =\rho+\sum_j\frac{h_j/n-\pi_j}{\pi_j}x_j
 \le (1+Ld_h)\rho.
\]
Multiplying by $w_n(h)=(1+Ld_h)^{-1}$ gives at most $\rho$. The difference between $w_{n-1}(h-e_j)$ and $w_n(h)$ is at most $2L/(n-1)$, since their frequency vectors have $\ell^1$ distance at most $2/(n-1)$. Using $h_j/(n\pi_j)\le1/\pi_j$ and the two order bounds on each $x_j$, the full coefficient is bounded above by $P_n(h)(1+H/(n-1))\rho$. Summing positive product differences proves
\[
 \frac1n\sum_i\xi_{XC_i}\otimes(\widetilde B_{n-1})_{C^{\ne i}}
 \le (1+H/(n-1))\rho\otimes\sigma^{\otimes n}.
\]
Take $B_{n-1}'=\widetilde B_{n-1}/\mu_{n-1}$ and $p_n=\mu_{n-1}/(1+H/(n-1))$. Equation \eqref{eq:mass10} gives the stated rate, including the trivial one-dimensional case (where the construction also works).

Divide the positive remainder in \eqref{eq:iid10} equally over the $n$ signals. This gives equiprobable labels and $P\ge p_nf(\xi)$ for every binary test. Apply the selection bound from the proof of Theorem~\ref{thm:selection}, namely the minimax identity with routing, to $\Gamma^{\otimes n}$. The elementary bounds $g_n^{\rm iid}\le\eeq(n)\le\est\le\eext$ use only product purity and readable flags. Taking the lower limit at each fixed pair before the supremum proves \eqref{eq:iiderr10} without density.
\end{proof}

\paragraph{A sharp two-letter benchmark.}
For this calculation restrict the state order in \eqref{eq:iid10} to nonnegative arrays in a fixed product basis. Take
\[
 \xi_{XC}=\tfrac12\bigl(|00\rangle\langle00|+|11\rangle\langle11|\bigr),
 \qquad \rho=\sigma=I_2/2 .
\]
The two signal bits agree with certainty, while the prescribed product mean gives independent uniform bits on the $n$ candidate registers. The optimal weight in \eqref{eq:iid10} for the diagonal bit model with an input-independent background is
\[
 p_n^{\rm opt}
 =1-2^{-n}\binom{n}{\lfloor n/2\rfloor},\qquad
 1-p_n^{\rm opt}\sim\sqrt{\frac{2}{\pi n}} .
\]
Indeed, let $b(j)$ be the distribution of the count of ones in the unused registers and set $P_n(j)=2^{-n}\binom nj$. Conditionally on input bit zero the inserted string has $j$ ones whenever the background has $j$ ones. On input bit one the same background gives $j+1$ ones. Domination by the product mean therefore gives
\[
 p_n b(j)\le \min\{P_n(j),P_n(j+1)\}\qquad(0\le j<n).
\] The sum of these minima is one minus the maximum mass, by unimodality. Choose $b(j)$ proportional to the minima and use uniform strings at each count. After insertion the law for each input is uniform within a count class, so the count inequalities suffice for the diagonal state order. Stirling's formula gives the asymptotic. This cost pertains to the specified insertion scheme. It places no lower bound on the error of general steering protocols.

\end{document}